\documentclass[11pt,letterpaper]{article}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xurl,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
pdfauthor={Christopher D. Long},pdftitle={Floor paths, miss bounds, and finite-support certificates for CLIMB caches}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}\newcommand{\Prb}{\mathbb P}
\newcommand{\one}{\mathbf1}\newcommand{\calL}{\mathcal L}
\newcommand{\FS}{\operatorname{FS}}
\title{Floor paths, miss bounds, and finite-support\\certificates for CLIMB caches}
\author{Christopher D. Long}
\date{3 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}\maketitle
\begin{abstract}
For weighted injective cache placements with arbitrary positive real row
exponents and request exponent, raising a common lower floor decreases the
hit probability. The decrease is strict off the uniform vector for a nonempty,
nonfull cache. For standard CLIMB, an extension of Coester's word injection
to repeated zero lengths gives the sharp factor-two comparison with the
optimal static cache, and a bound $1+1/\beta$ when the cache law is tempered
by $\beta\ge1$ while request weights remain fixed. We express every CLIMB
log-gap derivative as a sum of primitive kernels on $C+1$ through $2C+1$
labels. Integer transport identities prove nonnegative additive-gap coefficients and
strict log-gap, radial and log-radial monotonicity through capacity five for
every catalogue size. A grouped certificate extends strict monotonicity through
capacity nine for catalogues with at most three strength levels. For Zipf
requests the hit-rate derivative is positive at every positive exponent when
the catalogue size is at most ten. At every fixed capacity and each fixed
exponent in $(0,1]$ it is positive for sufficiently large catalogues, including
at reciprocal transition exponents. For arbitrary positive real row and
request exponents we prove local and eventual results, and give an exact
conditional avoidance formula for occupied labels. Unrestricted global
monotonicity at arbitrary capacity remains open.
\end{abstract}

\section{Scope and relation to existing work}
Under independent requests, CLIMB inserts a missed item at the last cache
position and promotes a hit by one position, leaving a first-position hit
unchanged. Its product-form stationary law and the failure of general
majorization monotonicity are established in earlier caching work
\cite{VanichpunMakowski}. This paper studies a weaker order obtained by
increasing sorted log-popularity gaps, together with a monotone equalization
path valid for all capacities. The Zipf special case of log-radial
monotonicity was already conjectured by Vanichpun
\cite[Conjecture~8.9]{VanichpunThesis}. Our global conclusions apply to
capacities at most five for all vectors, through nine for three-level
catalogues, and at every capacity for two levels. Section~\ref{sec:zipf}
treats the exponent and catalogue-size limits for Zipf strengths.
Section~\ref{sec:slice} gives a conditional occupancy formula.

For comparison, Long \cite[arXiv v1, Theorem~2.1]{LongLRU} proves strict radial monotonicity
for LRU at every capacity using its exponential-age representation.
That representation is specific to LRU and does not supply the corresponding
CLIMB theorem. Mizgerd \cite[Theorem~1.2]{Mizgerd} proves that full-list Transposition
reaches expected cost $\mathrm{OPT}+O(1)$ after polynomially many requests;
our finite-cache comparisons concern stationary performance. Recent work of
Wang, Desnoyers and Van Houdt \cite[Section~5]{ClockTTL} gives TTL approximations for
CLOCK-like policies and reports empirical Schur-concavity in that setting,
rather than an exact monotonicity theorem for CLIMB.

The word injection used in Section~\ref{sec:miss} is explicitly based on
Coester's Algorithm~1 \cite{Coester}. The additional step treats repeated
zero word lengths (uncached items); the finite-cache miss comparison follows
from it. We do not claim the original injection or its full-list per-item
bound as new. All computational statements below have fresh exact-arithmetic
records supplied with the manuscript. The package distinguishes recovered
drafts from newly assembled source and records the limits of this audit.

\section{Product-form placements and lower-floor paths}\label{sec:placements}
Let $W$ contain $N$ items with strengths $p_i>0$, and let $S$ be a set of
$C\le N$ \emph{labelled} rows with exponents $b_r>0$. Equal exponents do not
identify their rows. Define
\[
 I_W(S)=\sum_{\varphi:S\hookrightarrow W}\prod_{r\in S}p_{\varphi(r)}^{b_r},
 \qquad
 \pi_{W,S}(\varphi)=I_W(S)^{-1}\prod_{r\in S}p_{\varphi(r)}^{b_r}.
\]
The empty placement has weight one. Write $X=\varphi(S)$ and $u_i=\Prb(i\in X)$.
A request exponent $\rho>0$ gives request probabilities
$p_i^\rho/P_\rho$, where $P_\rho=\sum_i p_i^\rho$. Then
\[
 Y_\rho(W,S)=\sum_i p_i^\rho(1-u_i)
 =\frac{I_W(S\cup\{\rho\})}{I_W(S)},\qquad
 H=1-\frac{Y_\rho}{P_\rho}.
\]
The additional request row is labelled. If $C=N$, its partition function
is zero and $H=1$. CLIMB has $b_r=r$ for $1\le r\le C$ and $\rho=1$.
The function $H$ is unchanged by multiplying every strength by the same
positive number. This Gibbs model for general exponents need not be attached
to a specific implementation of a caching algorithm.

\begin{theorem}[Tied lower block]\label{thm:floor}
Partition $W=A\sqcup D$, where $|D|=n\ge1$. Items in $D$ have weight one;
item $i\in A$ has weight $s\alpha_i$. On
$J=\{s>0:s\alpha_i\ge1\text{ for all }i\in A\}$, $H(s)$ is nondecreasing.
If $0<C<N$ and the weights are nonuniform, then $H'(s)>0$.
\end{theorem}
\begin{corollary}[Coalescing floor paths]\label{cor:floor}
For $p^{\vee c}=(\max(p_i,c))_i$, the function $c\mapsto H(p^{\vee c})$
is nonincreasing on $[\min p,\max p]$. For $0<C<N$ and nonuniform $p$,
it is strictly decreasing on that interval. Uniform weights uniquely minimize
$H$, with value $C/N$, up to common scaling.
\end{corollary}
Different floor paths can merge, so these paths are not a foliation by
disjoint smooth leaves.
\section{Proof of Theorem \ref{thm:floor}}

\begin{lemma}[order]\label{lem:order}
If $p_i\ge p_l$ then $u_i\ge u_l$.
\end{lemma}
\begin{proof}
Composition with the transposition $(i\,l)$ is a bijection between placements with $i\in X$,
$l\notin X$ and placements with $l\in X$, $i\notin X$. If $i$ sits in row $r$ the weight ratio is
$(p_i/p_l)^{b_r}\ge1$. Hence $\pi(i\in X,l\notin X)\ge\pi(l\in X,i\notin X)$.
\end{proof}

\begin{lemma}[recursion]\label{lem:rec}
If $|W\setminus i|\ge|S|$ then
\[
 \frac{u_i}{1-u_i}=\sum_{r\in S}\frac{p_i^{\,b_r}}{Y_{b_r}(W\setminus i,\;S\setminus r)} .
\]
\end{lemma}
\begin{proof}
Splitting on the row occupied by $i$ gives
$I_W(S)=I_{W\setminus i}(S)+\sum_r p_i^{b_r}I_{W\setminus i}(S\setminus r)$, and
$1-u_i=I_{W\setminus i}(S)/I_W(S)$. Divide and use
$Y_{b_r}(V,S\setminus r)=I_V(S)/I_V(S\setminus r)$.
\end{proof}

\begin{lemma}[top items gain]\label{lem:U}
In the setting of Theorem \ref{thm:floor}, for every $S$ and every $i\in A$ the
inclusion probability $u_i(s)$ is nondecreasing on $J$.
\end{lemma}
\begin{proof}
Induction on $|S|$; the case $S=\emptyset$ is trivial. Fix $i\in A$ and put $V=W\setminus i$,
$A'=A\setminus i$. If $|V|<|S|$ then $u_i\equiv1$. Otherwise, by Lemma \ref{lem:rec},
\[
 \frac{u_i}{1-u_i}=\sum_{r\in S}\frac{\alpha_i^{\,b_r}}{\Phi_r(s)},\qquad
 \Phi_r(s)=s^{-b_r}\,Y_{b_r}(V,S\setminus r).
\]
Fix $r$, write $\rho=b_r$, $S'=S\setminus r$, and let $u'_j$ be the inclusion probabilities of the
system $(V,S')$. By symmetry the items of $D$ share one value $u'_D$, and
$\sum_{j\in A'}u'_j+n\,u'_D=|S'|$. Hence
\[
 \Phi_r(s)=\sum_{j\in A'}\alpha_j^{\rho}\,(1-u'_j)+s^{-\rho}\,n\,(1-u'_D)
 =\sum_{j\in A'}\alpha_j^\rho+s^{-\rho}(n-|S'|)-\sum_{j\in A'}\bigl(\alpha_j^\rho-s^{-\rho}\bigr)u'_j(s),
\]
and, differentiating and regrouping,
\[
 \Phi_r'(s)=-\rho\,s^{-\rho-1}\,n\,(1-u'_D)\;-\;\sum_{j\in A'}\bigl(\alpha_j^\rho-s^{-\rho}\bigr)\,\frac{d u'_j}{ds}\ \le\ 0 .
\]
Indeed $du'_j/ds\ge0$ by the induction hypothesis applied to $(V,S')$, and
$\alpha_j^\rho\ge s^{-\rho}$ because $s\alpha_j\ge1$. Since $\Phi_r>0$, every summand
$\alpha_i^{b_r}/\Phi_r(s)$ is nondecreasing, so the odds of $i$, and hence $u_i$, are nondecreasing.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:floor}]
With $A_\rho=\sum_{A}\alpha_i^\rho$ and $n\,u_D=|S|-\sum_A u_i$,
\[
 H(s)=\frac{\mathcal N(s)}{\mathcal D(s)},\qquad
 \mathcal N=|S|+\sum_{i\in A}\bigl((s\alpha_i)^\rho-1\bigr)u_i(s),\qquad \mathcal D=n+s^\rho A_\rho .
\]
By Lemma \ref{lem:U} and $(s\alpha_i)^\rho\ge1$ we have
$\mathcal N'\ge\rho s^{\rho-1}\sum_A\alpha_i^\rho u_i$, so
\[
 \mathcal N'\mathcal D-\mathcal N\mathcal D'\ \ge\ \rho s^{\rho-1}\Bigl[n\sum_A\alpha_i^\rho u_i-A_\rho\,n\,u_D\Bigr]
 =\rho s^{\rho-1}\,n\sum_{i\in A}\alpha_i^\rho\,(u_i-u_D)\ \ge 0
\]
by Lemma \ref{lem:order}.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:floor}]
Between consecutive distinct values of $p$ the set $D=\{i:p_i\le c\}$ is constant, and by
homogeneity $H(p^{\vee c})$ is the quantity $H(s)$ of Theorem \ref{thm:floor} with $s=1/c\in J$.
$H$ is continuous in $c$, and $p^{\vee \max p}$ is uniform, where $H=|S|/N$.
\end{proof}

\begin{proof}[Strictness in Theorem~\ref{thm:floor} and Corollary~\ref{cor:floor}]
When $0<C<N$, a placement containing item $i$ but not $l$ exists and has
positive weight. The transposition argument in Lemma~\ref{lem:order}
therefore gives $u_i>u_l$ if $p_i>p_l$. At a nonuniform tied-floor point
some $i\in A$ has $s\alpha_i>1$, so the final lower bound in the proof of
Theorem~\ref{thm:floor} is strictly positive. Between consecutive distinct
values of $p$, differentiation of $s=1/c$ gives a strictly negative floor
derivative. Continuity joins these finitely many intervals. The uniform
endpoint has hit probability $C/N$.
\end{proof}
\begin{remark}
Uniform minimality alone also follows immediately from the inclusion-order
lemma and the rearrangement inequality. The pathwise comparison is the
stronger assertion here. Empty and full caches have constant hit probability
zero and one, respectively.
\end{remark}

\section{A sharp comparison with the static cache}\label{sec:miss}
The following section adapts Coester's word map \cite{Coester}; all changes
needed for repeated zeros are stated, and its inverse is given explicitly.
\subsection{The truncated staircase law}
Fix $1\le C<N$ and positive strengths $p_1\ge\cdots\ge p_N$; normalization
is unnecessary until interpreting costs as probabilities. Write
\[
 \calL_{N,C}:=\left\{\lambda\in\{0,1,\ldots,C\}^N:
 \begin{array}{l}\text{each of $1,\ldots,C$ occurs once;}\\
 \text{$0$ occurs $N-C$ times}\end{array}\right\},
\]
\[
 Z_C(p)=\sum_{\lambda\in\calL_{N,C}}\prod_{a=1}^N p_a^{\lambda_a}.
\]
The finite CLIMB stationary distribution assigns probability
$Z_C^{-1}\prod_a p_a^{\lambda_a}$ to $\lambda$.
For completeness, detailed balance verifies this law directly. A request
to an item at level $r<C$ exchanges it with the item at level $r+1$;
a request to an uncached item exchanges levels zero and one with the unique
bottom item. In either case, if item $i$ is promoted and $j$ demoted, the
stationary weight ratio is $p_i/p_j$, while the forward and reverse request
probabilities have the same ratio. Positive requests make the finite chain
irreducible, so the displayed reversible law is its stationary distribution.

An item is cached exactly when $\lambda_a>0$; larger $\lambda_a$ means a
position nearer the front. In particular, uncached items have a common
level $0$, with no imposed order among them.

\begin{theorem}[Per-item bound with strict level inversions]\label{thm:strict}
For every $j$,
\[
 s_j^+:=\sum_{i<j}(p_i-p_j)\Prb(\lambda_j>\lambda_i)\le p_j.
\]
More strongly, after $p_i=\sum_{h=i}^N x_h$, every coefficient of
\[
 p_jZ_C(p)-
 \sum_{\lambda\in\calL_{N,C}}
 \biggl[\sum_{i<j}(p_i-p_j)\one_{\lambda_i<\lambda_j}\biggr]
 \prod_{a=1}^N p_a^{\lambda_a}
\]
is nonnegative.
\end{theorem}

\subsection{Coefficient sets and the extended injection}
Let $D=C(C+1)/2$ and fix a multi-index $d$ of total degree $D+1$.
Let $\Sigma_a=\{a,a+1,\ldots,N\}$.
A word tuple $w=(w_1,\ldots,w_N)$ is admissible if $w_a\in\Sigma_a^*$ and
$(|w_1|,\ldots,|w_N|)\in\calL_{N,C}$.
Its letter counts record the monomial obtained by expanding
$\prod_a(\sum_{h=a}^N x_h)^{|w_a|}$.

The positive coefficient counts admissible tuples $w$ with letter-count
vector $d-e_h$ for some $h\ge j$. Denote this set by $B$.
The negative coefficient counts pairs $(w,i)$ where $i<j$,
$|w_i|<|w_j|$, and the letter-count vector is $d-e_k$ for some
$i\le k<j$. Denote this set by $A$.
For any given tuple and $d$, the deficit letter is unique, so neither
set requires an additional marked deficit letter.
We construct an injection $A\hookrightarrow B$.

\subsection*{Forward map}
For an input $(w,i)$, recover its deficit $k\in[i,j-1]$, and set
\[
 L=|w_i|,\qquad U=|w_j|,\qquad m=U-L\ge1.
\]
Set $i_1=i$. For $t=2,\ldots,m$, let $i_t$ be the unique index with
$|w_{i_t}|=L+t-1$. Such an index exists and is unique because every
positive length $1,\ldots,C$ occurs once. Thus the active indices are
\[
 \{j,i_1,\ldots,i_m\}.
\]
If $L=0$, all zero words other than the marked word $w_i$ remain untouched.
This is the sole change to Coester's forward-map setup.

Split
\[
 w_j=\widetilde w_j b_1\cdots b_m,
 \qquad |\widetilde w_j|=L,
 \qquad b_t\ge j.
\]
Initialize a buffer $v$ to the one-letter word $k$, and process
$t=m,m-1,\ldots,1$ as follows.
\begin{enumerate}
\item If $i_t>j$, leave $w_{i_t}$ unchanged and prepend $b_t$ to $v$.
\item If $k<i_t<j$, write $w_{i_t}=u a_t$, set
      $\widetilde w_{i_t}=u b_t$, and prepend $a_t$ to $v$.
\item If $i_t\le k$, set $\widetilde w_{i_t}=w_{i_t}v$ and reset
      $v$ to the one-letter word $b_t$.
\end{enumerate}
All other words remain unchanged.
The exchange word in the second case is nonempty: $i_1=i\le k$, so an
exchange step has $t\ge2$ and original length $L+t-1\ge1$.

Every alphabet constraint is preserved. Exchange words receive letters
$b_t\ge j>i_t$. Receiver words have indices at most $k$, and all letters
that can enter the buffer are at least $k$.

The receiver words cyclically take the original lengths of the next
larger receiver words, with the largest taking $U$, while $w_j$ takes
length $L$. Nonreceivers keep their lengths. Therefore the multiset of
lengths is preserved, including its repeated zero lengths.

Since $i_1=i\le k$, the last step is a receiver step and leaves
$v=b_1$. All other removed letters are reinserted, while the original
deficit letter $k$ is inserted once. The output consequently has
letter-count vector $d-e_{b_1}$ with $b_1\ge j$, and belongs to $B$.

\subsection*{Inverse and the repeated-zero issue}
The following gives a unique preimage for every output in the image.
First recover $b_1$ as the deficit letter of the output and set
$L=|\widetilde w_j|$.
Let $U$ be the smallest output length strictly larger than $L$ whose
word ends in a letter less than $j$; let $k$ be that last letter.
The first forward receiver step creates exactly such a word of length
$U$, ending in $k$. Every output word of a length strictly between $L$
and $U$ ends in a letter at least $j$. Since all these lengths are
positive and unique, this recovers $U$ and $k$ unambiguously.

Recover the active index set by the formula
\[
 \boxed{\quad
 J=\{j\}\cup\{a:L<|\widetilde w_a|\le U\}.
 \quad}
\]
When $L=0$, this formula excludes precisely the untouched zero words.
When $L>0$, it is equivalent to Coester's original active-set definition,
because $j$ is the unique output word of length $L$.

The receiver indices are $J\cap\{1,\ldots,k\}$. Write them as
$r_1,\ldots,r_s$ in order of increasing output length.
Recover the marked input index as $i=r_1$ and the original lengths by
\[
 \ell_{\rm old}(r_1)=L,
 \qquad \ell_{\rm old}(r_{q+1})=|\widetilde w_{r_q}| (q<s),
 \qquad \ell_{\rm old}(j)=U.
\]
Nonreceiver active indices keep their output lengths.
These rules recover the unique indices $i_t$ of original lengths
$L+t-1$.

Initialize a reverse buffer to $b_1$ and process $t=1,\ldots,m$.
For a receiver, the current buffer is the one-letter word $b_t$;
split its output word at the recovered original length, retain the
prefix as the original word, and set the buffer to the removed suffix.
For a tail step, take $b_t$ from the first buffer letter, remove it,
and keep the word unchanged.
For an exchange, take $b_t$ from the output word's final letter,
replace that letter by the first buffer letter $a_t$, and remove
$a_t$ from the buffer.
Finally restore $w_j=\widetilde w_jb_1\cdots b_m$ and leave all indices
outside $J$ unchanged. Each operation reverses its corresponding
forward step. Thus the preimage is unique.

This proves $|A|\le|B|$ for each coefficient and establishes
Theorem~\ref{thm:strict}.

\subsection{The miss-ratio bound}
Let $A=\{1,\ldots,C\}$ be the optimal static cache, and let
$T=\sum_{j>C}p_j$. Write $M=\E\sum_{i:\lambda_i=0}p_i$ for the
unnormalized CLIMB miss rate; actual miss probabilities divide $M$
and $T$ by the common total strength $\sum_i p_i$.

\begin{corollary}[Sharp miss-ratio bound]\label{cor:two}
For all $N>C\ge1$ and all positive request probabilities,
\[
 \boxed{\qquad M\le 2T,\qquad
 \frac{\textnormal{CLIMB miss probability}}
      {\textnormal{optimal static miss probability}}\le2.\qquad}
\]
For every fixed $N>C\ge1$, the supremum of this ratio is $2$.
Moreover, if $G=Z_CM$ is the miss numerator, the polynomial
$2TZ_C-G$ has nonnegative coefficients in ordered gap variables.
\end{corollary}

\begin{proof}
In any cache state, the set $A\setminus\mathrm{cache}$ of omitted
top-$C$ items and the set $\mathrm{cache}\setminus A$ of cached tail
items have the same cardinality. Match them by any bijection.
For every matched pair $(i,j)$, $i\le C<j$ and
$\lambda_i=0<\lambda_j$, so $p_i-p_j\ge0$.
Consequently, statewise,
\begin{align*}
 \sum_{i\in A\setminus\mathrm{cache}}p_i
 -\sum_{j\in\mathrm{cache}\setminus A}p_j
 &=\sum_{(i,j)\,\mathrm{matched}}(p_i-p_j)\\
 &\le \sum_{j>C}\sum_{i<j}
       (p_i-p_j)\one_{\lambda_i<\lambda_j}.
\end{align*}
Taking expectations and using Theorem~\ref{thm:strict} gives
\[
 M-T\le\sum_{j>C}s_j^+\le\sum_{j>C}p_j=T.
\]
For the coefficient assertion, fix any matching rule depending only
on the cache state and labels. Subtracting the matched pairs from
the full tail inversion sum leaves a sum of individual differences
$p_i-p_j$ with $i<j$. Each has nonnegative gap coefficients, as does
every state weight. Thus
\[
 2TZ_C-G
 =\sum_{j>C}(p_jZ_C-Z_Cs_j^+)
  +Z_C\sum_{j>C}s_j^+-(G-TZ_C)
\]
is a sum of polynomials with nonnegative gap coefficients, by
Theorem~\ref{thm:strict} and the statewise remainder just described.

For sharpness, fix positive top weights $u_1,\ldots,u_C$ and positive
tail weights $v_{C+1},\ldots,v_N$, put $p_i=u_i$ for $i\le C$ and
$p_j=\varepsilon v_j$ for $j>C$, and let $V=\sum_{j>C}v_j$.
For sufficiently small $\varepsilon$, these top items are the static
optimum. The top-only partition is
\[
 Z_0=\operatorname{per}\bigl[u_i^r\bigr]_{i,r=1}^C>0.
\]
Then $Z_C=Z_0+O(\varepsilon)$.
The direct tail requests from top-only states contribute
$\varepsilon VZ_0$ to the miss numerator.
Every first-order state containing a tail item places that item in
the unique exponent-$1$ slot. If top item $i$ is omitted, its
contribution to the good-item miss numerator is
\[
 \varepsilon V u_i
 \operatorname{per}\bigl[u_a^r\bigr]_{a\ne i,\ r=2,\ldots,C}.
\]
Summing over $i$ gives another $\varepsilon VZ_0$ by expansion of the
exponent-$1$ column. All other contributions are $O(\varepsilon^2)$.
Thus the full miss numerator is
$2\varepsilon VZ_0+O(\varepsilon^2)$, while
$T Z_C=\varepsilon VZ_0+O(\varepsilon^2)$.
Their ratio tends to $2$. Normalizing the weights does not change it.
\end{proof}

\begin{corollary}[A quantitative strict comparison]\label{cor:strict-two}
For positive sorted strengths, let $D=C(C+1)/2$ and
$(N)_C=N!/(N-C)!$. Then
\[
 1\le\frac{M}{T}\le
 2-\frac{(N-C)(N)_C p_N^{D+1}}{T Z_C(p)}<2.
\]
The lower equality holds exactly at uniformity.
\end{corollary}
\begin{proof}
Every cache state has miss cost at least $T$. At nonuniformity, some
size-$C$ subset has strictly smaller total strength than a maximizing
subset, and every subset has positive stationary probability; hence $M>T$.
For the upper bound, the polynomial $2TZ_C-G$ has nonnegative gap
coefficients by Corollary~\ref{cor:two}. At $x_1=\cdots=x_{N-1}=0$,
all strengths equal $x_N$ and its value is
$(N-C)(N)_C x_N^{D+1}$. Retaining this baseline term proves the bound.
\end{proof}

\begin{corollary}[A bound depending on inverse temperature]
Keep the request strengths $p$ fixed and replace the cache law by
\[
 \Prb_\beta(\lambda)\ \propto\ \prod_i p_i^{\beta\lambda_i},
 \qquad \beta\ge1.
\]
Then
\[
 \sum_{i<j}(p_i-p_j)\Prb_\beta(\lambda_j>\lambda_i)
 \le\frac{p_j}{\beta},
 \qquad
 \frac{M_\beta}{T}\le1+\frac1\beta.
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:strict} to $q_i=p_i^\beta$ and divide its
per-item inequality by $q_j$. Since $r^\beta-1\ge\beta(r-1)$ for
$r\ge1$ and $\beta\ge1$, the first assertion follows. Repeat the
matching argument in Corollary~\ref{cor:two} for the second.
\end{proof}
This changes the Gibbs law while keeping the weights used to assess
miss cost equal to $p$. The assertion is a family of bounds at fixed
temperatures, and does not assert monotonicity of $M_\beta$.
For $0<\beta<1$, even the two-item capacity-one model has unbounded
static-miss ratio as $p_2/p_1\downarrow0$.

\section{Log-gap derivatives and finite-support lifting}\label{sec:lift}
For the rest of the paper the cache is standard CLIMB unless otherwise
stated. Sort $p_1\ge\cdots\ge p_N>0$ and write
$g_k=\log p_k-\log p_{k+1}$, $1\le k<N$. Increasing $g_k$ alone multiplies
the first $k$ strengths by a common factor. Consequently
\[
 \partial_{g_k}H=E_kH,\qquad E_k=\sum_{i\le k}p_i\partial_{p_i}.
\]
Set $b=(1,\ldots,C)$ and
\[
 Z=I_{N,b},\quad P=\sum_i p_i,\quad F=ZP,\quad
 G=I_{N,(b,1)},\quad K=F-G=\sum_{r=1}^C I_{N,b+e_r}.
\]
The identity for $K$ partitions the independent request according to its
collision with a cache row. It preserves labelled multiplicities even when
two exponents agree. Both $G$ and $K$ have degree
$d=C(C+1)/2+1$, and
\begin{equation}\label{eq:R}
 F^2\partial_{g_k}H=G E_kF-F E_kG
 =G E_kK-K E_kG=:R_{N,C,k}.
\end{equation}
Every monomial of $G$ uses $C+1$ labels and every monomial of $K$ uses $C$.
Thus a term of $R$ uses between $C+1$ and $2C+1$ labels.

Let $\FS_m$ retain the monomials using all $m$ variables, and define
\[
 Q_{m,C,\ell}(p)=\frac{\FS_m R_{m,C,\ell}(p)}{p_1\cdots p_m},
 \quad C+1\le m\le2C+1,\quad1\le\ell<m.
\]
These are integral polynomials; set $Q_{m,C,0}=Q_{m,C,m}=0$.
For $U=\{u_1<\cdots<u_m\}$ put $p_U=(p_{u_1},\ldots,p_{u_m})$ and
$\ell(U)=|U\cap\{1,\ldots,k\}|$.
\begin{theorem}[Support lifting]\label{thm:lift}
For every $N>C$,
\begin{equation}\label{eq:lift}
 R_{N,C,k}(p)=
 \sum_{m=C+1}^{\min(N,2C+1)}\ \sum_{\substack{U\subseteq[N]\\|U|=m}}
 \left(\prod_{i\in U}p_i\right)Q_{m,C,\ell(U)}(p_U).
\end{equation}
Therefore nonnegative primitive kernels on the ordered positive chamber,
for a fixed $C$, prove log-gap monotonicity for every $N>C$.
\end{theorem}
\begin{proof}
Expand the two labelled placements in each product of \eqref{eq:R} and group
them by the union $U$ of their labels. Increasing relabelling of $U$ as
$[m]$ preserves exponents and multiplicities, and turns $E_k$ into
$E_{\ell(U)}$. This contribution is the full-support part of
$R_{m,C,\ell(U)}$. It vanishes when $\ell(U)=0$. When $\ell(U)=m$, the
Euler operator multiplies both $G$ and $K$ by their common degree $d$, so
it also vanishes. Factoring out the product of the variables proves the
identity, and all factors outside $Q$ are positive.
\end{proof}

Put $p_i=x_i+\cdots+x_m$ and denote the resulting polynomial by
$\widehat Q_{m,C,\ell}(x)$. Nonnegative coefficients suffice for chamber
nonnegativity. They also lift coefficientwise to the ambient gaps:
$p_{u_j}-p_{u_{j+1}}$ and $p_{u_m}$ are sums of ambient gaps, and
$\prod_{i\in U}p_i$ has nonnegative ambient-gap coefficients.
This is a sufficient condition, not a proved equivalence.

\begin{theorem}[Certified capacities]\label{thm:cert}
For $1\le C\le5$, all $N>C$, every nonuniform positive ordered $p$, and
every $1\le k<N$, one has $\partial_{g_k}H_{N,C}(p)>0$.
At uniformity every such derivative is zero.
\end{theorem}
\begin{proof}
Section~\ref{sec:cert} gives the direct coefficient check through capacity
four. The block identities in Theorem~\ref{thm:flow} give coefficient
nonnegativity for all required primitive kernels through capacity five. Support lifting
gives nonnegativity of every derivative. For strictness take $m=C+1$.
The first-layer formula of Theorem~\ref{thm:layers} gives
\[
 [x_jx_m^{D-1}]\widehat Q_{m,C,\ell}
 =(m!)^2\bigl(m\min(\ell,j)-\ell j\bigr)>0,
 \qquad D=C(C+1)+2-m.
\]
Since $x_m>0$, this makes the smallest-support kernel positive at every
nonuniform ordered vector. Given $k$, choose $U$ of size $C+1$ containing
both indices $1$ and $N$. It crosses the cut and is nonuniform, so its
contribution to \eqref{eq:lift} is positive. Symmetry and homogeneity give
zero derivatives at uniformity.
\end{proof}

\begin{corollary}[Radial and log-radial paths]\label{cor:radial}
For $1\le C\le\min(5,N-1)$ and a nonuniform positive probability vector $p$, both
\[
 \theta\longmapsto H\left((1-\theta)\frac{\one}{N}+\theta p\right)
 \quad(0\le\theta\le1),\qquad
 \beta\longmapsto H\left(\frac{(p_i^\beta)_i}{\sum_i p_i^\beta}\right)
 \quad(\beta\ge0)
\]
are strictly increasing; derivatives are positive away from their uniform
endpoints. For two-level vectors both statements hold at every nonempty,
nonfull capacity $1\le C<N$.
\end{corollary}
\begin{proof}
For $q_i=(1-\theta)/N+\theta p_i$,
\[
 \frac{d}{d\theta}\log\frac{q_k}{q_{k+1}}
 =\frac{p_k-p_{k+1}}{Nq_kq_{k+1}}\ge0.
\]
For the second path the gap derivative is
$\log(p_k/p_{k+1})\ge0$. At least one is positive; combine the chain rule
with Theorem~\ref{thm:cert}. For two-level vectors, homogeneity turns either
path into the tied-floor family of Theorem~\ref{thm:floor}.
\end{proof}
\section{A positive decomposition at maximal support}
For $r\in[C]$ and a set $V$ of size $2C-2$, define
\[
 J_r(V)=I_{V,(t-1,t-1:\ t\in[C]\setminus\{r\})}.
\]
Zero exponents are permitted here; the rows remain labelled. In particular,
$J_1(\varnothing)=1$ at $C=1$.

\begin{theorem}[All capacities, maximal support]\label{thm:max}
Let $m=2C+1$. Then
\begin{align}
 Q_{m,C,\ell}(p)
 ={}&\sum_{r=1}^C\ \sum_{i\le\ell<j}
       \sum_{z\notin\{i,j\}}J_r([m]\setminus\{i,j,z\})\notag\\
 &\quad\times\left[
 r(p_i p_j)^{r-1}(p_i-p_j)
 +p_z^{r-1}(p_i^r-p_j^r)\right].\label{eq:max}
\end{align}
Consequently $\widehat Q_{2C+1,C,\ell}$ has nonnegative integer coefficients
for every $C\ge1$ and $1\le\ell<2C+1$.
\end{theorem}
\begin{proof}
Fix the collision row $r$. At maximal support the $C$ hit slots and $C+1$
miss slots have disjoint labels. After division by $\prod p_i$, each ordinary
row $t\ne r$ occurs twice with exponent $t-1$, once with score $+t$ and
once with score $-t$. Swapping the labels of those two slots preserves their
monomial weight and cancels their score contribution.

The three remaining distinguished slots, denoted $A,B,D$, have exponents
$r,r-1,0$ and scores $r+1,-r,-1$. Their score in the upper block is
\[
 (r+1)\mathbf1_{A\le\ell}-r\mathbf1_{B\le\ell}
 -\mathbf1_{D\le\ell}
 =r(\mathbf1_{A\le\ell}-\mathbf1_{B\le\ell})
 +(\mathbf1_{A\le\ell}-\mathbf1_{D\le\ell}).
\]
For the first difference, pair assignments obtained by swapping $A,B$.
Only pairs straddling the cut survive. Their contribution, with $D=z$, is
$r(p_i p_j)^{r-1}(p_i-p_j)$. For the second difference, swap $A,D$;
with $B=z$, the contribution is $p_z^{r-1}(p_i^r-p_j^r)$.
Summing all assignments of the remaining labelled slots gives $J_r$ and
proves \eqref{eq:max}, with no factorial normalization.

For $i<j$, $p_i-p_j=x_i+\cdots+x_{j-1}$ and
\[
 p_i^r-p_j^r=(p_i-p_j)\sum_{a=0}^{r-1}p_i^{r-1-a}p_j^a.
\]
Every factor in \eqref{eq:max} therefore has nonnegative gap coefficients.
\end{proof}

\begin{proposition}[Arbitrary exponents at maximal support]
Let $b_1,\ldots,b_C,\rho$ be positive integers and use request exponent $\rho$.
The corresponding maximal-support primitive kernel also has nonnegative
gap coefficients. In \eqref{eq:max}, replace the bracket for row $r$ by
\begin{align*}
 &b_r p_z^{\rho-1}(p_i p_j)^{b_r-1}(p_i^\rho-p_j^\rho)\\
 &\hspace{1cm}+\rho p_z^{b_r-1}(p_i p_j)^{\rho-1}(p_i^{b_r}-p_j^{b_r}),
\end{align*}
and let $J_r$ have two labelled copies of each exponent $b_t-1$, $t\ne r$.
For arbitrary positive real exponents, the same formula proves pointwise
nonnegativity on the positive ordered chamber, without asserting polynomial
coefficient positivity.
\end{proposition}
\begin{proof}
The three distinguished exponents after division are
$b_r+\rho-1,b_r-1,\rho-1$, with scores $b_r+\rho,-b_r,-\rho$.
The two transposition pairings in the preceding proof give the displayed
bracket. For integer exponents the remaining powers are nonnegative integers;
for real exponents all monomial factors are positive and both power
differences have the required sign.
\end{proof}

\section{Matching compression}\label{sec:matching}
Set $h=2C+1-m$, the intersection size of a hit placement and a miss placement.
Take $C$ red slots and $C+1$ blue slots. Choose a collision row $r\in[C]$;
the red exponents are $(1,\ldots,r+1,\ldots,C)$ and the blue exponents are
$(1,\ldots,C,1)$, with the last entry a distinguished request slot.

Choose a partial matching $M$ of size $h$ from red to blue slots. Each matched
pair is one item; each unmatched slot is one item. There are exactly $m$
components. For a component $v$, let $e_v$ and $f_v$ be its red and blue
exponents, with the absent color assigned zero, and put
\[
 t_v=e_v+f_v-1,\qquad s_v=e_v-f_v.
\]
Assign these $m$ components bijectively to the ordered item labels. A direct
expansion gives
\begin{equation}\label{eq:matching}
 Q_{m,C,\ell}(p)=
 \sum_{r,M,\sigma}
 \left(\sum_{i\le\ell}s_{\sigma(i)}\right)
 \prod_{i=1}^m p_i^{t_{\sigma(i)}}.
\end{equation}
Every full-support hit/miss pair determines exactly one matching and one
assignment, so this identity preserves all multiplicities.

There are only
\[
 B_h=\binom Ch(C+1)_h
\]
matchings before assignment of item labels, where $(q)_h=q!/(q-h)!$.
They can be collected into exponent shapes. For a descending shape $\lambda$,
write $n_a$ for the multiplicity of exponent $a$, and let
\[
 V_\lambda(a)=\sum_{\substack{r,M:\operatorname{sort}(t)=\lambda}}
                   \sum_{v:t_v=a}s_v.
\]
Define the pointed coefficient
\[
 w_\lambda(a)=\frac{\prod_b n_b!}{n_a}V_\lambda(a).
\]
For every exponent vector $u$ of shape $\lambda$,
\begin{equation}\label{eq:orbit}
 [p^u]Q_{m,C,\ell}=\sum_{i\le\ell}w_\lambda(u_i).
\end{equation}
Indeed, fixing the component at a specified label leaves
$(n_a-1)!\prod_{b\ne a}n_b!$ assignments producing that exponent vector.
The current verifier \texttt{scripts/certify.py} implements \eqref{eq:orbit}.

\section{All first and second gap layers}
Set
\[
 d=\frac{C(C+1)}2+1,\quad D=2d-m=C(C-1)+1+h,
\]
\[
 \kappa=(m-2)!\binom Ch(C+1)_h C(C+1),\qquad
 \tau=C+\frac{hd}{C(C+1)},
 \qquad L_j=m\min(\ell,j)-\ell j.
\]
Here $D$ is the total degree of $Q$. A gap layer counts only the factors
$x_1,\ldots,x_{m-1}$, not the baseline variable $x_m$.

\begin{theorem}[Positive first and second layers]\label{thm:layers}
For every allowed $C,m,\ell$, the baseline coefficient vanishes and
\[
 [x_jx_m^{D-1}]\widehat Q_{m,C,\ell}=\kappa L_j>0
 \qquad(1\le j<m).
\]
For $C\ge2$ and $1\le a\le b<m$,
\begin{align}
 &[x_a x_b x_m^{D-2}]\widehat Q_{m,C,\ell}\notag\\
 &\quad=\frac{\kappa}{1+\mathbf1_{a=b}}
 \left[(\tau-1)L_a+
 \frac{D-\tau}{m-2}\bigl((b-2)L_a+aL_b\bigr)\right]>0.
 \label{eq:quadratic}
\end{align}
For $C=1,m=2$, $\widehat Q=2x_1^2+4x_1x_2$; for $C=1,m=3$,
the kernels have degree one.
\end{theorem}
\begin{proof}
In \eqref{eq:matching}, sample $r,M,\sigma$ uniformly; there are
$T=C B_h m!$ triples. The component powers satisfy
$\sum_v t_v=D$ and $\sum_v s_v=0$. Write
\[
 S_1=\sum_v s_vt_v,\qquad S_2=\sum_v s_vt_v^2.
\]
Before averaging over the collision row, a direct calculation gives
\[
 S_1=\sum_v(e_v^2-f_v^2)=2r,
\]
\[
 S_2=3r^2-r+\sum_{v\text{ matched}}e_vf_v(e_v-f_v).
\]
A given red/blue pair belongs to a uniform size-$h$ matching with probability
$h/[C(C+1)]$. Since both exponent lists have sum $d$,
\[
 \sum_{i,j}e_i f_j(e_i-f_j)
 =d\left(\sum_i e_i^2-\sum_j f_j^2\right)=2rd.
\]
Averaging first over $M$ and then over $r$ yields
\[
 \E S_1=C+1,\qquad
 \E S_2=C(C+1)+\frac{hd}{C}=(C+1)\tau.
\]
In particular $T\E S_1/[m(m-1)]=\kappa$.

For $C\ge2$ (hence $m\ge3$), exchangeability of item labels gives the following
first and second derivatives of $Q$ at $p=\mathbf1$, with
$\chi_i=\mathbf1_{i\le\ell}$:
\[
 \partial_i Q=\kappa(m\chi_i-\ell),\qquad
 \partial_i^2 Q=\kappa(\tau-1)(m\chi_i-\ell),
\]
\[
 \partial_i\partial_j Q
 =\frac{\kappa(D-\tau)}{m-2}
       \left(m(\chi_i+\chi_j)-2\ell\right)\quad(i\ne j).
\]
For example, the off-diagonal formula follows from
$\sum_{i\ne j}s_i t_i t_j=DS_1-S_2$; the contributions of a score at a
third, distinct label sum to $-2(DS_1-S_2)$.
Since $\partial_{x_a}=\sum_{i\le a}\partial_{p_i}$ at fixed baseline,
summing these formulas proves the linear and quadratic coefficient formulas.
The repeated-variable Taylor coefficient is divided by two.

Finally $L_j>0$ for $1\le j,\ell<m$, and
\[
 \tau-1=C-1+h\left(\frac12+\frac1{C(C+1)}\right)>0,
\]
\[
 D-\tau=(C-1)^2+h\left(\frac12-\frac1{C(C+1)}\right)\ge0
 \qquad(C\ge2).
\]
When $b\ge2$, both summands in the bracket of \eqref{eq:quadratic} are
nonnegative and the first is positive. When $a=b=1$, the second summand
vanishes and the first is positive. The $C=1$ cases follow directly.
\end{proof}

Thus a negative coefficient, should one exist, must have overlap $h\ge1$
and non-baseline gap degree at least three. This is a localization of the
remaining problem, not a proof of the remaining coefficients.

\section{A uniform neighborhood at every capacity}\label{sec:local}
The support argument also gives a local theorem beyond staircase exponents.
Write $H_{b,\rho}$ for the hit probability of the product-form model in
Section~\ref{sec:placements}, and let $B=\sum_{r=1}^C b_r$.

\begin{theorem}[Local strict log-gap monotonicity]\label{thm:local}
Fix $C\ge1$ and positive real $b_1,\ldots,b_C,\rho$. There is an
$\varepsilon=\varepsilon(C,b,\rho)>0$, independent of $N$, such that for
every $N>C$ and every nonuniform ordered positive vector satisfying
\[
 p_1/p_N<1+\varepsilon,
\]
all proper log-gap derivatives of $H_{b,\rho}$ are strictly positive.
Consequently radial and log-radial paths increase strictly while they
remain in this neighborhood, apart from their uniform endpoints.
\end{theorem}
\begin{proof}
Use $F=I_{N,b}P_\rho$, $G=I_{N,(b,\rho)}$ and
$K=\sum_r I_{N,b+\rho e_r}$. Then
$F^2 E_kH_{b,\rho}=GE_kK-KE_kG$ as before. Grouping pairs of labelled
placements by their support proves the same lifting identity as
\eqref{eq:lift}. For real exponents define a support contribution by this
labelled expansion, before collecting powers. Thus its primitive kernel
is a finite sum of real powers, smooth on the positive orthant; polynomial
coefficient positivity is not needed here.

For support $m$ and overlap $h=2C+1-m$, use the same matchings as in
\eqref{eq:matching}. In collision row $r$, the red exponents are
$b+\rho e_r$ and the blue exponents are $(b,\rho)$. For each component
set $t_v=e_v+f_v-1$ and $s_v=e_v-f_v$. Regardless of the matching,
\[
 \sum_v s_v=0,\qquad
 \sum_v s_vt_v=\sum e_v^2-\sum f_v^2=2\rho b_r.
\]
The square sums on the right run over the red and blue slots separately;
each slot occurs once, whether matched or not. Summing over bijections
of the $m$ components to item labels shows, for
$\chi_i=\mathbf1_{i\le\ell}$,
\[
 Q_{m,b,\rho,\ell}(\mathbf1)=0,\qquad
 \partial_{p_i}Q_{m,b,\rho,\ell}(\mathbf1)
 =\kappa_{b,\rho,m}(m\chi_i-\ell),
\]
where
\[
 \kappa_{b,\rho,m}
 =2\rho B\,(m-2)!\binom Ch(C+1)_h>0.
\]
Indeed, for a fixed matching and row, the contribution of a score at the
same label as the differentiated power is $(m-1)!\sum_v s_vt_v$;
at a specified different label it is $-(m-2)!\sum_v s_vt_v$.
Adding the $\ell$ possible score labels gives the displayed formula.

Normalize $p_m=1$ and write $p_i=1+\sum_{j=i}^{m-1}y_j$. Then
\[
 \partial_{y_j}Q_{m,b,\rho,\ell}(\mathbf1)
 =\kappa_{b,\rho,m}\bigl(m\min(\ell,j)-\ell j\bigr)>0.
\]
There are only finitely many triples $(m,\ell,j)$, with
$C+1\le m\le2C+1$ and $1\le\ell,j<m$. By continuity, choose one
$\varepsilon>0$ so that these partial derivatives stay positive when
$y_j\ge0$ and $\sum_jy_j<\varepsilon$. Integrating along $t\mapsto ty$
proves that every such primitive kernel is nonnegative, and strictly
positive unless its strength vector is uniform.

Every subset of an ambient vector with $p_1/p_N<1+\varepsilon$ satisfies
the same ratio bound after normalization. Support lifting therefore gives
nonnegative derivatives. A support of size $C+1$ containing both $1$ and
$N$ crosses any proper cut and is nonuniform, so its contribution is
strictly positive. The chain-rule calculation in
Corollary~\ref{cor:radial} applies unchanged to $H_{b,\rho}$.
\end{proof}

This is an analytic existence theorem: no numerical radius is claimed.
It gives, in particular, a strictly increasing initial segment of every
nonconstant radial or log-radial path, at every capacity. It does not
establish either path's global monotonicity.

\begin{proposition}[Quadratic response at uniformity]\label{prop:hessian}
For fixed $N>C\ge1$, set $p_i=e^{z_i}$ and $\bar z=N^{-1}\sum_i z_i$.
As $z\to0$,
\[
 H_{b,\rho}(e^z)=\frac CN+
 \frac{\rho B(N-C)}{N^2(N-1)}
 \sum_i(z_i-\bar z)^2+O(\|z\|^3).
\]
\end{proposition}
\begin{proof}
At uniformity all labelled injections are equally likely. If $T_j$ is
item $j$'s assigned exponent, zero when absent, differentiating the Gibbs
law gives $\partial_{z_j}u_i=\operatorname{Cov}(\mathbf1_{i\in X},T_j)$.
Its diagonal value is $B(N-C)/N^2$, and its off-diagonal value is
$-B(N-C)/(N^2(N-1))$. Hence
\[
 u_i=\frac CN+\frac{B(N-C)}{N(N-1)}(z_i-\bar z)+O(\|z\|^2).
\]
The request probability is
$q_i=1/N+(\rho/N)(z_i-\bar z)+O(\|z\|^2)$.
Use the exact identity
$H-C/N=\sum_i(q_i-1/N)(u_i-C/N)$, which follows from
$\sum_iq_i=1$ and $\sum_i u_i=C$, to obtain the expansion.
\end{proof}

\section{Eventual monotonicity along every log-radial path}\label{sec:eventual}
The earlier eventual-Zipf result \cite[Theorem~5]{VanichpunMakowski} has the following
extension to arbitrary fixed strength vectors and positive exponents.

\begin{theorem}[Eventual strict log-radial monotonicity]\label{thm:eventual}
Fix $N>C\ge1$, positive real row exponents $b$, request exponent $\rho>0$,
and a nonuniform positive vector $p$. Let $r$ be the multiplicity of its
largest entry and put $L=\min(1,C/r)$. There are $A,\delta,\eta>0$ such that
\[
 L-H_{b,\rho}(p^\beta)
 =A e^{-\delta\beta}\bigl(1+O(e^{-\eta\beta})\bigr),
\]
\[
 \frac{d}{d\beta}H_{b,\rho}(p^\beta)
 =A\delta e^{-\delta\beta}\bigl(1+O(e^{-\eta\beta})\bigr)
 \qquad(\beta\to\infty).
\]
In particular, the path is eventually strictly increasing.
\end{theorem}
\begin{proof}
The placement weight is
$\exp(\beta\sum_a b_a\log p_{\varphi(a)})$. As $\beta\to\infty$ its
finite Gibbs law concentrates on assignments maximizing this exponent.
If $r\ge C$, every maximizing assignment uses only maximum-strength items:
replacing a smaller item by an unused maximum strictly increases the
exponent. Symmetry among the $r$ maxima gives each inclusion probability
$C/r$ in the limit. If $r<C$, every maximizing assignment contains all
$r$ maxima, by the same replacement argument. Meanwhile, request
probabilities concentrate uniformly on the maximum-strength items.
Thus $H_{b,\rho}(p^\beta)\to L$.

For every finite $\beta>0$ the hit probability is strictly less than $L$.
This is immediate when $r\le C$, since a nonfull cache and positive
request weights give a positive miss probability. If $r>C$, let $u_*$
be the common inclusion probability of the maxima. The order lemma gives
$H\le u_*$, while $r u_*<C$ because at least one lower-strength item has
positive inclusion probability. Thus $H<C/r$.

Write $H=K/F$ with $F=I_{N,b}P_\rho$ and
$K=\sum_a I_{N,b+\rho e_a}$. Along $p^\beta$, both are finite sums of
real exponentials with positive coefficients. The nonzero exponential
sum $LF-K$ is positive for all $\beta>0$. After collecting equal
exponents, its leading coefficient $a$ is therefore positive. Let its
leading exponent be $\alpha$, and let $f>0$, $\gamma$ be the corresponding
coefficient and exponent for $F$. The limit already proved forces
$\alpha<\gamma$. Hence $A=a/f>0$ and $\delta=\gamma-\alpha>0$ give the
first formula. Finite exponential sums have a positive gap to their next
distinct exponent (or no remainder); their differentiated expansions have
the same exponential remainder control. Differentiating the quotient
therefore gives the second formula, without differentiating an arbitrary
big-$O$ estimate.
\end{proof}

Together with Theorem~\ref{thm:local}, this proves strict increase near
both ends of every nonconstant log-radial path. The intervening compact
range remains uncontrolled at unrestricted capacity. Neither result
proves global log-radial monotonicity or global radial monotonicity.

\section{Why individual exponent shapes do not suffice}
An attempted proof that treats each exponent shape separately fails. At
$C=3,m=6,\ell=1$, the shape
\[
 \lambda=(4,3,1,0,0,0)
\]
has pointed coefficients
\[
 w_\lambda(4)=-6,\quad w_\lambda(3)=24,\quad
 w_\lambda(1)=-12,\quad w_\lambda(0)=-2.
\]
Its contribution to $[x_1^4x_2^3x_3]\widehat Q$ is $-6$. In the complete
kernel the same coefficient is $234$, with exactly the contributions
\[
 \begin{array}{c|r}
 \text{shape}&\text{contribution}\\\hline
 (6,1,1,0,0,0)&180\\
 (5,2,1,0,0,0)&60\\
 (4,3,1,0,0,0)&-6
 \end{array}
\]
This is not a counterexample to primitive-kernel positivity. It shows that
cancellation between shapes is necessary for this particular proof route.
A successful sign-eliminating map must be allowed to change the exponent
shape, hence the overlap arrangement or row assignments.

The general idea of interpreting gap coefficients as word counts and proving
positivity by a sign-eliminating injection has a precedent in Coester's
transposition-rule analysis \cite{Coester}. That theorem concerns a different
polynomial and does not imply the kernel inequalities here.

\section{Exact certificates and audit record}\label{sec:cert}
The fresh verifier constructs primitive polynomials from partial matchings
and exponent orbits using \eqref{eq:matching}--\eqref{eq:orbit}. Its independent
reference construction forms $F=ZP$, $G$, and $GE_\ell F-FE_\ell G$ directly,
then retains full-support monomials and divides by $p_1\cdots p_m$.
These constructions agree coefficient by coefficient for every support at
$C\le3$ and for $C=4$, $m=5,6$. The maximal-support formula is separately
checked for all 20 cuts at $C\le4$.

Every required gap polynomial through $C=4$ was regenerated from scratch
using arbitrary-precision integers in Python~3.14 and python-flint~0.9.0:
\begin{center}
\begin{tabular}{rrrrr}\toprule
$C$&support sizes&kernels&nonzero coefficients&negative\\\midrule
1&2--3&3&6&0\\
2&3--5&9&272&0\\
3&4--7&18&19,469&0\\
4&5--9&30&2,691,998&0\\\midrule
Total&&60&2,711,745&0\\\bottomrule
\end{tabular}
\end{center}
Each record stores the number of terms, minimum nonzero coefficient and a
SHA-256 digest of its complete coefficient table. A digest is an integrity
record, not a substitute for evaluating every coefficient; the verifier
performs the latter. The formulas prove an infinite family in $N$ only
because Theorem~\ref{thm:lift} reduces fixed capacity to these finite cases.

The standard-library word-map checker exhausts 212,401 negative coefficient
objects over
\[
 (N,C)=(2,1),(3,1),(3,2),(4,1),(4,2),(4,3),(5,2),(5,3).
\]
It verifies alphabet constraints, the length multiset, the output deficit,
the exact inverse and collision freedom for each fixed coefficient problem.
This supplements the general injection proof. Independent rational checks
also cover 150 tied-floor/odds-recursion instances and 180 miss comparisons
at integer temperatures. Random or finite checks do not establish the
real-exponent floor theorem or the unrestricted conjectures.

The original whole-catalogue checker was also replayed for every
$2\le N\le7$, $1\le C<N$, and proper cut: all 91 derivative polynomials
had nonnegative gap coefficients, covering 83,951,246 nonzero coefficients.
Equation~\eqref{eq:R} therefore also proves nondecreasing log-gap behavior in
these finite catalogue regimes, including $C=5,6$ where applicable. This
does not yield arbitrary-catalogue-size statements at those capacities.

The structural checker verifies the first two layer formulas against exact
gap expansions and checks the support identity at catalogue sizes larger
than the primitive supports. The extension checker independently verifies 240 generalized first-gap
 derivatives, 12 generalized maximal-support identities, 350 uniform
 covariances, 45 quadratic directional coefficients, 15 strict-miss
 remainder polynomials, 55 rational-exponent derivatives near uniformity,
 and 110 eventual log-radial asymptotics. These checks supplement the
 analytic proofs, without extrapolating their universal claims from data.
 Complete commands, version information, machine-readable records and
 preserved original drafts accompany this paper.

\section{Block transport and three-level catalogues}\label{sec:transport}

Consider a cut with $\ell$ upper labels and $m-\ell$ lower labels. For an
exponent vector $e$ sorted within each block let $M_e$ be the average of
$p^e$ under the two block permutation groups. If a monomial has coefficient
$a_e$ and orbit size $s_e$, its orbit contributes $B_eM_e$ with $B_e=s_ea_e$.
These integers are determined by the labelled matching expansion in
Section~\ref{sec:matching} (equations~\eqref{eq:matching}--\eqref{eq:orbit}).
A directed edge transfers one unit of exponent from an upper label $i$ to
a lower label $j$ and re-sorts within blocks. Intermediate orbits of zero
coefficient are allowed.

\begin{theorem}[Block certificates]\label{thm:flow}
For $1\le C\le5$, every required $\widehat Q_{m,C,\ell}$ has nonnegative
integer coefficients in the additive gaps $x_1,\ldots,x_m$. Along
$p_i=q_i^{-\alpha}$ for any ordered positive bases $q_1\le\cdots\le q_N$,
the expansion of $F^2(dH/d\alpha)$ in distinct products $t^{-\alpha}$ has
nonnegative cumulative coefficients in order of increasing $t$.
For nonconstant bases at least one proper cumulative coefficient is positive.
\end{theorem}
\begin{proof}
For an edge $e\to f$ the common within-block permutation $\sigma$ gives
\[
 M_e-M_f=\operatorname{avg}_\sigma
 p^{\sigma(e-\mathbf e_i)}(p_{\sigma(i)}-p_{\sigma(j)}).
\]
Here $\sigma(i)<\sigma(j)$. The last difference is a sum of consecutive
additive gaps, and the monomial is a product of nonnegative powers of sums
of gaps. Thus every coefficient of the edge difference is nonnegative.
On an exponential path each paired difference is $a^{-\alpha}-b^{-\alpha}$
with $0<a\le b$. Its cumulative coefficient at threshold $t$ is
$\mathbf1_{\{a\le t<b\}}$.

The accompanying integer witnesses give weights $w_{ef}\ge0$ whose
outflow minus inflow equals $B_e$ at each orbit, including zero-mass
orbits. Collecting coefficients gives $Q=\sum w_{ef}(M_e-M_f)$. The
numbers of witnesses and positive edge weights are:
\[
\begin{array}{c|rrrrr|r}
 C&1&2&3&4&5&\text{total}\\ \hline
 \text{kernels checked}&1&3&7&12&19&42\\
 \text{positive weights}&2&31&492&6724&87771&95020
\end{array}
\]
These are all $C+1\le m\le2C$, $1\le\ell\le\lfloor m/2\rfloor$.
The verifier reconstructs orbit masses from the matching formula, validates
the edge endpoints, and balances every listed weight. Swapping the two
blocks negates the kernel by homogeneity, and reverses each directed edge,
giving the complementary cuts. At $m=2C+1$ equation~\eqref{eq:max} is
already a positive sum of ordered monomial differences after factoring
$p_i^r-p_j^r$. Together these cover all 105 kernels. Integrality of the
resulting additive-gap coefficients follows from the original integer
polynomial and integer substitution.

In \eqref{eq:lift} the support factor multiplies both products of a paired
difference by the same positive base. The chain rule takes the sum of
these lifted kernels with weights $\log(q_{k+1}/q_k)\ge0$. This proves the
cumulative claim. Strictness follows from the first-layer argument in
Theorem~\ref{thm:cert} and at least one strict gap in the bases. If every
proper cumulative coefficient vanished, the derivative would vanish
identically, since the coefficient total at uniformity is zero.
\end{proof}

At $(C,m,\ell)=(6,12,1)$ the witness in
\texttt{transport\_obstruction.json} specifies nine generators of a
forward-closed set. Membership means that the upper exponent has decreased
weakly and each sorted lower part has increased weakly relative to one of
the generators, at fixed total degree 32. Direct enumeration gives 5,048
states and total $B_e=39{,}916{,}800=11!$ from 310 nonzero masses.
Summing outflow minus inflow over a forward-closed set gives a nonpositive
total. The witness therefore excludes this directed transport for that
kernel. Its gap coefficients and its values can still be nonnegative.

\begin{theorem}[Three levels]\label{thm:three}
For $C\le9$, $N>C$ and nonuniform positive strengths with at most three
distinct values, every proper $E_kH$ is strictly positive. Both paths of
Corollary~\ref{cor:radial} are strictly increasing in this class.
\end{theorem}
\begin{proof}
Scale the successive strengths to $q_0=1$, $q_1=1+x$, $q_2=1+x+y$ with
positive integer multiplicities $n_0,n_1,n_2$. At the top-group cut the
numerator is $R=q_2(G\partial_yF-F\partial_yG)$. Compute $Z,G$ by assigning
each successive labelled row of exponent $r$ to group $g$ with multiplier
$(n_g-k_g)q_g^r$, where $k_g$ counts labels already used in that group.
Start with unit mass at $(0,0,0)$ and sum terminal weights. Convert each
power of $n_g$ to falling factorials via Stirling numbers of the second
kind. For $C=1,\ldots,9$ the successive numbers of nonzero coefficients of
$R$ in $x,y$ and the three falling factorials are
\[
 56,\ 789,\ 5553,\ 25988,\ 92823,\ 273793,\ 700534,\ 1606320,\ 3376506.
\]
The complete integer sign checks in \texttt{certify\_three\_level.py}
give zero negatives. Each falling factorial of a nonnegative integer is
nonnegative, even if its order exceeds the integer. For fixed positive
multiplicities the polynomial is therefore coefficientwise nonnegative.
On any nonzero gap ray it is positive sufficiently near the origin
by Theorem~\ref{thm:local}, hence positive on the whole ray. The other
group boundary follows by tied-floor scaling. By symmetry a cut inside a
group linearly interpolates between its two boundary derivatives, counting
the endpoint derivatives at 0 and $N$ as zero. Two levels follow directly
from the floor theorem and the same interpolation. The chain rule concludes.
\end{proof}

\section{Zipf exponents and the large-catalogue limit}\label{sec:zipf}
Set $p_i=i^{-\alpha}$. The sign asked for in Vanichpun's Conjecture~8.9 is
$H'_{N,C}(\alpha)>0$ for $\alpha>0$ as a sufficient condition for strict
miss-rate decrease. The derivative at zero vanishes.

\begin{proposition}[Whole exponent intervals at finite catalogue size]
For $2\le N\le10$ and $1\le C<N$, the Zipf derivative is positive at every
$\alpha>0$.
\end{proposition}
\begin{proof}
Replace $i^{-\alpha}$ by the monomial of its prime valuations in variables
$X_q=q^{-\alpha}$. The derivative numerator is the sum over primes $q$ of
$\log q$ times $KX_q\partial_qG-GX_q\partial_qK$. Group its monomials by
their integer product $t$ in increasing order and write $S_t$ for the sum
of their coefficients through $t$. The total at uniformity vanishes.
For the 45 pairs, \texttt{certify\_dirichlet.py} constructs the polynomials
by a labelled-row subset recurrence over items. It verifies all 7,593,090
proper prefixes to be strictly positive by outward-rounded 160-bit Arb
enclosures of integer linear forms in prime logarithms. Finite summation
by parts expresses the numerator as the sum of $S_t(t^{-\alpha}-
t_{\rm next}^{-\alpha})$ over proper prefixes. All summands are positive.
\end{proof}

Write $S_e=\sum_{i\le N}i^{-e\alpha}$, $b=(1,\ldots,C)$, and decompose
the hit probability into positive summands:
\[
 H=\sum_{r=1}^C h_r,\qquad h_r=\frac{I_{N,b+\mathbf e_r}}{S_1I_{N,b}}.
\]
For a fixed labelled row list $a$, write $T$ for its sublist with
$a_j\alpha>1$ and $J_T$ for the corresponding infinite injective sum
($J_\varnothing=1$). Sample $T$ from its injective law truncated at $N$,
and independently sample each remaining row with law $i^{-a_j\alpha}/S_{a_j}$.
Then $I_{N,a}$ equals the truncated core sum times $\prod_{j\notin T}S_{a_j}$
times the probability of no remaining collision. Each forbidden equality
involves at least one independent row, whose largest atom is $1/S_{a_j}$.

\begin{theorem}[Fixed capacity]\label{thm:zipflarge}
For every fixed $C\ge1$ and each fixed $0<\alpha\le1$, the derivative
$H'_{N,C}(\alpha)$ is positive for all sufficiently large $N$.
The threshold is uniform on compact subsets of
$(0,1)\setminus\{1/2,\ldots,1/(C+1)\}$.
\end{theorem}
\begin{proof}
First work on a compact interval away from the reciprocal thresholds and
the endpoints. The relative error in replacing $I_{N,a}$ by
$J_T\prod_{j\notin T} S_{a_j}$ is $O(N^{-\delta})$ for some $\delta>0$.
Indeed the omitted core tails are polynomially small, as are the maximal
diffuse atoms. Differentiated tails cost $O(\log N)$ by summation of
$i^{-a_j\alpha}\log i$. The derivative of the collision probability is
bounded by that probability times $O(\log N)$ by the centered score of the
finite sample. For diffuse rows $S_e=N^{1-e\alpha}/(1-e\alpha)$ with
the same relative and differentiated error orders by integral comparison.

For $\alpha<1/(C+1)$ this gives $NH=A_C+o(1)$ and $NH'=A_C'+o(1)$, where
\[
 A_C=C+\sum_{r=1}^C\frac{r\alpha^2}{1-(r+1)\alpha}.
\]
Every summand is strictly increasing with positive derivative. For
$1/(C+1)<\alpha<1/C$ the term $h_C$ dominates and
\[
 H\sim (1-\alpha)(1-C\alpha)\zeta((C+1)\alpha)N^{(C+1)\alpha-2},
 \qquad H'/H\sim(C+1)\log N.
\]
Here each lower-row term and its derivative are $O(1/N)$, while the
leading power exceeds $N^{-1}$ on the interval. For $1/C<\alpha<1$,
let $T$ now be the nonempty cache core. Bumping a core row contributes
$J_{T+\mathbf e_r}/J_T+O(N^{-\delta})$ to $S_1H$. Bumping a diffuse row
contributes $O(N^{-\delta})$, by $S_{r+1}/S_r$ if it stays diffuse, or
$O(1/S_r)$ otherwise. Thus $S_1H$ has a positive smooth limit with
differentiated errors $O(N^{-\delta}\log N)$ and $H'/H\sim\log N$.
Shrinking $\delta$ absorbs lower-order terms. The estimates apply uniformly
on each closed subinterval of these regimes.

It remains to treat $\alpha=1/k$, $1\le k\le C+1$, \emph{at the threshold
itself}. Put $L=\log N$. Integral comparison gives $S_k\sim L$ and the
mean of $\log i$ under the normalized critical row is asymptotic to $L/2$.
For $e<k$ it is $L+O(1)$, and for $e>k$ it is bounded. Define
\[
 w_k(e)=\begin{cases}e&e<k,\\ k/2&e=k,\\ 0&e>k.\end{cases}
\]
For every fixed list $a$, each noncore row has largest atom $o(1)$, so the
collision probability tends to zero, even for repeated critical rows.
The total score $\sum_j a_j\log i_j$ is bounded by $(\sum_j a_j)L$.
Conditioning on collision avoidance therefore changes its mean by $o(L)$.
Core rows under the truncated injective law have uniformly bounded
logarithmic moments by absolute summability and a positive normalizer.
Taking the derivative of the \emph{finite} partition sum now gives
\[
 I_{N,a}\sim J_T\prod_{j\notin T}S_{a_j},\qquad
 -\frac{\partial_\alpha\log I_{N,a}}{L}\longrightarrow\sum_j w_k(a_j).
\]
Consequently $h'_r/(h_r L)\to w_k(1)+w_k(r)-w_k(r+1)$.
For clarity the dominant terms and the resulting limits are
\[
\begin{array}{c|c|c}
 \text{threshold case} &\text{dominant row indices}&\lim H'/(HL)\\ \hline
 k=C+1 &r=C&k/2\\
 2\le k=C&r=C&1+k/2\\
 2\le k<C&r>k&1\\
 k=1,\ C=1&r=1&1\\
 k=1,\ C>1&r>1&1/2
\end{array}
\]
To see the dominance, compare the summands after multiplying by the common
$S_1$. Bumping a row $r<k-1$ gives order $N^{-1/k}$, bumping $r=k-1$
gives order $L N^{-1/k}$, bumping $r=k$ gives order $1/L$, and bumping
$r>k$ gives order one. Only existing rows enter this list. The core ratios
in these equivalents are finite and positive. Finally $H'/(HL)$ is the
average of $h'_r/(h_rL)$ with weights $h_r/H$. Each displayed limit is
positive. This is a pointwise result at the thresholds and supplies no
uniform estimate on a shrinking transition interval.
\end{proof}

\section{Occupancy on a conditioned matching}\label{sec:slice}
Guetz's use of clocks and uniform deadline matchings for Luce permutations
\cite[version~2, Lemma~4.1]{Guetz}, where the conditional matching lemma is credited to Long,
motivates conditioning the CLIMB placement on auxiliary
thresholds. Uniform slice sampling and permutation updates have classical
antecedents \cite{Neal,AD,Zhong}. For the standard staircase, another exact
representation is to take independent Poisson counts of means $tp_i$, $t>0$,
and condition on the histogram $1,\ldots,C,0,\ldots,0$. The count vector
assigning $r$ to $\varphi(r)$ has probability proportional to
$\prod_r p_{\varphi(r)}^r$ since all exponential, factorial and time
factors are constant on the event.

For general positive $b_r$ draw independent $U_r$ uniformly on
$(0,p_{\varphi(r)}^{b_r})$ given the placement. Conditional on $U=u$ the
placement is uniform over injections into the row sets
$A_r=\{i:p_i>u_r^{1/b_r}\}$, since the densities cancel the placement
weights. These sets are nested prefixes in decreasing strength order.
Order the rows so that $A_1\subseteq\cdots\subseteq A_C$ (reindexing only
within this argument) and put $d_j=|A_j|-j+1>0$ on a feasible slice.

\begin{proposition}[Conditional avoidance]\label{prop:avoid}
Writing $X$ for the occupied labels and $z_+=\max(z,0)$, for any set $S$
\[
 P_u(S):=\Prb(X\cap S=\varnothing\mid U=u)
   =\prod_{j=1}^C\left(1-\frac{|A_j\cap S|}{d_j}\right)_+ .
\]
For disjoint $S,T$, $P_u(S\cup T)\le P_u(S)P_u(T)$. In particular, distinct
occupancy indicators have nonpositive conditional covariance.
\end{proposition}
\begin{proof}
Without restrictions there are $\prod_j d_j$ injections, since all $j-1$
previously used labels lie in $A_j$ at step $j$. Removing $S$ preserves
nesting and gives $\prod_j(d_j-|A_j\cap S|)_+$ matchings, including zero
when a step is infeasible. Dividing proves the formula. For $x,y\ge0$,
$(1-x-y)_+\le(1-x)_+(1-y)_+$. Apply this factor by factor, then take
singleton sets and use $\operatorname{Cov}(1-I,1-J)=\operatorname{Cov}(I,J)$.
\end{proof}
The checker \texttt{check\_slice\_avoidance.py} compares the product with
direct enumeration for every feasible sorted prefix profile up to $N=6$,
including impossible avoidance events. This gives an exact conditional hit probability by summing
$p_i^\rho(1-P_u(\{i\}))/P_\rho$ over labels. Averaging introduces dependence
through the random thresholds. A comparison along an unrestricted parameter
path still requires control of that dependence and the derivative of the
request weights.

\section{Counterexamples, qualifications, and open problems}
Ordinary majorization is too strong. For $C=3,N=4$, set
\[
 p=(4/5,9/50,1/100,1/100),\qquad
 q=(9/10,2/25,1/100,1/100).
\]
Then $q$ majorizes $p$, yet exact computation gives
\[
 H(p)-H(q)=\frac{7229787433884}{15346933948827845}>0.
\]
This is an exact instance of the known obstruction in
\cite{VanichpunMakowski}; it is not claimed as a new phenomenon.

The sharp factor-two result concerns standard CLIMB. For a one-slot Gibbs
law with strengths $(1,\varepsilon)$, cache exponent $\beta\in(0,1)$ and
ordinary requests, the static-miss ratio is
\[
 \frac{\varepsilon^\beta+\varepsilon}
 {\varepsilon(1+\varepsilon^\beta)}\longrightarrow\infty.
\]
Thus the temperature restriction is substantive. Also, the per-item inversion
comparison uses strict levels: two uncached items are never an inversion.
Artificially ordering the zeros can invalidate that comparison.

The two temperature paths in this paper are different. The bound
$M_\beta/T\le1+1/\beta$ changes the cache Gibbs law but keeps request weights
fixed. Log-radial monotonicity changes both cache and request popularities.
The first bound does not prove monotonicity in temperature.

\begin{conjecture}
All primitive CLIMB kernels have nonnegative coefficients after ordered-gap
substitution, at every capacity and support size.
\end{conjecture}
This would imply unrestricted strict log-gap, radial and log-radial
monotonicity by support lifting and the first-layer formula. The maximal
support and first two layers are proved above; a possible negative coefficient
must have overlapping placements and at least three non-baseline gap factors.
The individual-shape counterexample shows that a shape-preserving positivity
argument cannot suffice.

The capacity-five certificates in Theorem~\ref{thm:flow} settle the
coefficient conjecture through $C=5$, including supports $8,9,10$.
At $C=6$ the obstruction in Section~\ref{sec:transport} leaves the
conjecture itself open.
Theorems~\ref{thm:local} and~\ref{thm:eventual} settle a neighborhood
of uniformity and the eventual log-radial regime, respectively, not these
global questions. The broader assertion that two independent positive-exponent placements have
decreasing disjointness probability in every log-gap remains conjectural too.
Floor monotonicity does not imply either of these unrestricted assertions.

\section*{Reproducibility and AI provenance}
Source, exact verification scripts and audit records are available at
\url{https://github.com/long-mathematics/climb-cache-monotonicity}.
This manuscript was assembled and revised with AI assistance under the
author's direction, including proof analysis, exposition and verification
code. The November~30 audit and local extensions were developed with
OpenAI Codex. The December revision incorporates the transport, three-level
and Zipf certificates, the threshold proof and the conditional matching calculation.
Some parts have been checked and understood by a human;
the AI audit and exact computations do not constitute human review of
every argument or a proof-assistant formalization.

\end{document}